\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[a4paper,textwidth=6.32in,textheight=9.65in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs,bm,enumitem}
\usepackage{microtype}
\usepackage[unicode,colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Monomial immanants of skew Jacobi--Trudi matrices},
 pdfauthor={QIANYI YE, JIAYI GUO},pdfsubject={A proof of the Stanley--Stembridge conjecture for the functions of Abreu and Nigro},
 pdfkeywords={symmetric functions, immanants, theta functions, MV cycles}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}

\DeclareMathOperator{\eig}{eig}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Imm}{Imm}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexpaper}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\allowdisplaybreaks[2]
\begin{document}
\title[Monomial immanants of skew Jacobi--Trudi matrices]{Monomial immanants of skew Jacobi--Trudi matrices}
\author{QIANYI YE, JIAYI GUO}
\date{\today}
\begin{abstract}
We prove that every monomial immanant of a skew Jacobi--Trudi matrix
is Schur positive. Equivalently, the symmetric functions
\(E^\theta_{\lambda/\mu}\) in the Stanley--Stembridge conjecture are \(h\)-positive.
Write \(G=UDL\), where \(U\) is upper unitriangular, \(D\) is diagonal
and \(L\) is lower unitriangular of the same order \(M\geq 4\).
For \(\alpha\vdash M\) we regard the monomial symmetric function
\(m_\alpha\) of the eigenvalues of \(G\) as a polynomial in the
diagonal entries of \(D\) and the parameters of a fixed elementary
factorization of \(L\). Each coefficient is a nonnegative integral
combination of regular theta functions on the upper unitriangular group.
For \(M\) sufficiently large, a single such coefficient gives the
monomial immanant of a prescribed submatrix of \(U\).
The Toeplitz substitution \(U_{ij}\mapsto h_{j-i}\) takes the regular
theta functions to Schur-positive symmetric functions, as follows
from the interpretation of the Mirkovi\'c--Vilonen basis in the
homology of the affine Grassmannian.
\end{abstract}
\maketitle

\section{Introduction}

The Jacobi--Trudi identity expresses the skew Schur function
\(s_{\lambda/\mu}\) as the determinant of the matrix
\[
 H_{\lambda/\mu}=(h_{\lambda_i-i-\mu_j+j})_{1\le i,j\le n}.
\]
Here \(\mu\subseteq\lambda\), both partitions are padded with zeros
to length \(n\), and \(h_j\) is the complete symmetric function, with
\(h_0=1\) and \(h_j=0\) for \(j<0\). By the Littlewood--Richardson
rule this determinant is Schur positive. Stembridge \cite{Stem}
conjectured the same positivity for every monomial immanant.
We prove his conjecture in the equivalent form given by Stanley
and Stembridge \cite{SS}.

For a partition \(\rho\) of \(n\), let \(\phi^\rho\) be the virtual
character of \(S_n\) with Frobenius characteristic the monomial
symmetric function \(m_\rho\). The corresponding \emph{monomial
immanant} of an \(n\times n\) matrix \(A\) is
\[
 \Imm_{\phi^\rho}(A)=\sum_{w\in S_n}\phi^\rho(w)\prod_{i=1}^n A_{i,w(i)} .
\]
For \(\rho=(1^n)\) we recover the determinant, since
\(m_{(1^n)}=e_n\), the elementary symmetric function of degree \(n\),
is the Frobenius characteristic of the sign character. For
\(\rho=(2,1)\) the power sum expansion \(m_{(2,1)}=p_2p_1-p_3\)
gives weights \(0,2,-3\) on the identity, the transpositions and
the three-cycles, respectively.

For example, take \(\lambda=(2,2,1)\), \(\mu=(1)\) and \(n=3\). Then
\[
 H_{\lambda/\mu}=
 \begin{pmatrix}h_1&h_3&h_4\\1&h_2&h_3\\0&1&h_1\end{pmatrix},
 \qquad
 \Imm_{\phi^{(2,1)}}(H_{\lambda/\mu})
       =4h_3h_1-3h_4=s_{(4)}+4s_{(3,1)} .
\]

Following Abreu and Nigro \cite{AN}, put \(d=|\lambda|-|\mu|\)
and write \(\tau(w)\) for the cycle type of \(w\). In two alphabets
\(X,Y\) define
\begin{equation}\label{eq:kernel}
 F_{\lambda/\mu}(X,Y)
 =\sum_{w\in S_n}p_{\tau(w)}(Y)
       \prod_{i=1}^n h_{\lambda_i-i-\mu_{w(i)}+w(i)}(X)
 =\sum_{\theta\vdash d}s_\theta(X)E^\theta_{\lambda/\mu}(Y).
\end{equation}
Thus \(E^\theta_{\lambda/\mu}\) has degree \(n\), the order of the
matrix. By the Pieri rule
\[
 E^\theta_{\lambda/\mu}=\sum_{w\in S_n} K_{\theta,d(w)}p_{\tau(w)},
 \qquad d_i(w)=\lambda_i-i-\mu_{w(i)}+w(i),
\]
where \(K_{\theta,a}\) counts semistandard tableaux of shape \(\theta\)
and content \(a\), and is zero if some \(a_i<0\).

\begin{theorem}\label{thm:main}
For every \(\mu\subseteq\lambda\),
\(n\ge\ell(\lambda)\), \(\theta\vdash d\) and \(\rho\vdash n\),
\[
                    [h_\rho]E^\theta_{\lambda/\mu}\in\Z_{\ge0}.
\]
\end{theorem}

To see the equivalence, recall that the bases \(\{h_\rho\}\) and \(\{m_\rho\}\) are dual for the
Hall scalar product. Hence
\(
 [h_\rho]p_{\tau(w)}=\langle m_\rho,p_{\tau(w)}\rangle=\phi^\rho(w)
\),
and comparison of the coefficients of \(s_\theta(X)h_\rho(Y)\)
in \eqref{eq:kernel} gives
\begin{equation}\label{eq:duality}
 [h_\rho]E^\theta_{\lambda/\mu}
  =[s_\theta]\Imm_{\phi^\rho}(H_{\lambda/\mu}).
\end{equation}
In our example, \(E^{(3,1)}_{\lambda/\mu}=2p_1^3+2p_2p_1=4h_2h_1\).

Stanley and Stembridge \cite{SS} proved the conjecture for border
strips. When \(\theta\) is a hook, Lesnevich~\cite{Les} expressed
the corresponding immanant character as a nonnegative integral sum
of Stanley--Stembridge characters. Hikita's theorem on chromatic
symmetric functions \cite{Hik} gives \(h\)-positivity of their
Frobenius characteristics. Zeng et al.~\cite{Zeng} obtained the
same decomposition for all nonempty skew shapes and all \(\theta\)
with \(\theta_2\leq 2\).

For fixed \(\rho\), Haiman's theorem \cite{Hai} expresses the
coefficient in \eqref{eq:duality} as a nonnegative integral linear
combination of the values \(\phi^\rho(C'_w(1))\), where \(C'_w\)
denotes a Kazhdan--Lusztig basis element. McNulty proved that these
values are nonnegative whenever \(\rho\) is a hook \cite{McH}
and verified their nonnegativity for all \(\rho\) when \(n\leq 10\)
\cite{McN}.

Tang \cite{TangS} proved Stembridge's conjecture \cite{Stem} that
monomial immanants are nonnegative on totally nonnegative matrices.
For \(G\in\GL_M\), \(M\geq 2\) and \(\alpha\vdash M\), Tang
identifies
\(m_\alpha(\eig G)/\det G\) with a single theta function in an
annular chart. Write \(G=UDL\), with \(U\) upper unitriangular,
\(D\) diagonal and \(L\) lower unitriangular. We keep \(U\) variable
and take coefficients in the parameters of \(D\) and \(L\).

Let \(N_M\subset\SL_M\) be the upper unitriangular group, with
tautological matrix \(U\). A regular theta function on \(N_M\)
is an \(\mathcal A\)-theta function for the prefix-minor seed of
Section~\ref{sec:upper} which belongs to \(\C[N_M]\).
Our main result on submatrices is the following.

\begin{theorem}\label{thm:expansion}
Let \(R=(r_1<\dots<r_n)\), \(C=(c_1<\dots<c_n)\) be lists of positive
integers with \(r_i\le c_i\). If \(M>\max\{c_n,2n,3\}\) and \(\rho\vdash n\),
then \(\Imm_{\phi^\rho}(U_{R,C})\) is a finite nonnegative integral
linear combination of regular theta functions on \(N_M\).
\end{theorem}

The freedom to choose \(R\) and \(C\) separately accounts for skew
shapes. Indeed, for \(r_i=b-\lambda_i+i\), \(c_i=b-\mu_i+i\) and
\(b\ge\lambda_1\), the substitution \(U_{ij}\mapsto h_{j-i}\)
takes \(U_{R,C}\) to \(H_{\lambda/\mu}\).

We prove that every coefficient of
\(m_\alpha(\eig(UDL))\) in the parameters of \(D\) and \(L\)
has a regular theta expansion with nonnegative integral coefficients
(Proposition~\ref{prop:fcoeff}). To obtain the expansion
\eqref{eq:fcoeff}, we use Tang's freezing formula \cite{TangQ}
and compute the exponents of the two seams in prefix minors.
Lemma~\ref{lem:sparse} picks out a single coefficient for the
prescribed \(R,C\) by taking \(\alpha=(M-n,\rho)\).

Finally, Tang's comparison theorem \cite{TangV} identifies the
regular theta basis with the Mirkovi\'c--Vilonen (MV) basis.
In Section~\ref{sec:affine} we show that the Toeplitz substitution
agrees, up to the standard involution, with passage from an MV cycle
to the symmetric function representing its homology class.

\section{Extracting a submatrix immanant}\label{sec:extract}

For a square matrix \(A\), let \(m_\rho(\eig A)\) denote the value of
\(m_\rho\) on its eigenvalues, counted with multiplicity. This is a
polynomial in the entries of \(A\). We use the following identity of
Tang \cite{TangS}, which also follows from the trace expansion of
Pylyavskyy \cite{Pyl}.

\begin{lemma}\label{lem:squarefree}
For \(A\) of order \(n\), \(Z=\diag(z_1,\ldots,z_n)\) and \(\rho\vdash n\),
\[
 [z_1\cdots z_n]\,m_\rho(\eig(AZ))=\Imm_{\phi^\rho}(A).
\]
\end{lemma}
\begin{proof}
By the Frobenius formula,
\[
 m_\rho(\eig(AZ))=\frac1{n!}\sum_{w\in S_n}\phi^\rho(w)
                  \prod_{\text{cycles }c\text{ of }w}\tr((AZ)^{|c|}).
\]
In a squarefree term the indices assigned to the \(n\) positions
of the cycles form a permutation \(\pi\) of \([n]\). The resulting
product of entries of \(A\) is the one indexed by \(\pi w\pi^{-1}\).
Summing first over \(w\) gives the same immanant for every \(\pi\).
\end{proof}

Put \(r=M-1\) and \(W=(r,\ldots,1)(r,\ldots,2)\cdots(r)\).
Index the letter \(j\) in the block ending in \(b\) by \((b,j)\).
In the order of \(W\) form the product
\[
 L=\prod_{b=1}^{r}\ \prod_{j=r,r-1,\ldots,b}
       (1+\ell_{b,j}E_{j+1,j}),\qquad D=\diag(t_1,\ldots,t_M),
\]
where \(E_{ij}\) are the matrix units. All parameters are independent.
For \(\alpha\vdash M\) write
\begin{equation}\label{eq:coeff}
 m_\alpha(\eig(UDL))=\sum_{a,b}t^a\ell^b f_{\alpha,a,b}(U).
\end{equation}
We take \(f_{\alpha,a,b}=0\) if either exponent vector has a negative
entry. For an index set \(A\) write \(t_A=\prod_{j\in A}t_j\), and
use the same convention for \(\ell\).

\begin{lemma}\label{lem:sparse}
Under the hypotheses of Theorem~\ref{thm:expansion}, put \(p=M-n\) and
\(S=\{(r_i,j):1\le i\le n,\ r_i\le j<c_i\}\). Then
\begin{equation}\label{eq:select}
 \Imm_{\phi^\rho}(U_{R,C})
   =[t_Ct_M^p\ell_S]\,m_{(p,\rho)}(\eig(UDL)).
\end{equation}
\end{lemma}
\begin{proof}
First move \(D\) to the right. Since \(LD=D(D^{-1}LD)\),
the change from \(UDL\) to \(ULD\) multiplies each \(\ell_{b,j}\)
by \(t_j/t_{j+1}\). Thus, in the Laurent ring in the \(t_j\),
\[
 [\ell_S]\,m_{(p,\rho)}(\eig(ULD))
    =\frac{t_R}{t_C}\,[\ell_S]\,m_{(p,\rho)}(\eig(UDL)).
\]
It suffices to extract \(t_Rt_M^p\ell_S\) from the polynomial for \(ULD\).

Set \(\ell_{b,j}=0\) off \(S\), put \(t_{r_i}=z_i\), \(t_M=y\),
and set the other diagonal entries to zero. Since \(c_n<M\), the
last row of \(UL\) is \(e_M^{\mathsf t}\). Deleting the zero columns
of \(ULD\) and the corresponding rows leaves the matrix
\[
 \begin{pmatrix}(UL)_{R,R}Z& *\\0&y\end{pmatrix}.
\]
The deleted indices contribute only zero eigenvalues. As \(p>n\),
the part \(p\) occurs just once in \((p,\rho)\). Taking the coefficient
of \(y^p\) leaves \(m_\rho(\eig((UL)_{R,R}Z))\). By
Lemma~\ref{lem:squarefree} it remains to show that
\[
 [\ell_S]\,\Imm_{\phi^\rho}((UL)_{R,R})=\Imm_{\phi^\rho}(U_{R,C}).
\]

Each permutation term uses every column \(r_i\) exactly once.
Follow the vectors \(e_{r_i}\) through the factors of \(L\) from
right to left. At the letter \((b,j)\in S\) exactly one vector must
move from \(e_j\) to \(e_{j+1}\) to supply the factor \(\ell_{b,j}\).
The selected blocks act in decreasing order of \(i\). When the block
ending in \(r_i\) acts, the vectors already moved are at \(c_k>c_i\)
for \(k>i\), and those with \(k<i\) are still at \(r_k<r_i\).
Hence the successive letters \(r_i,\ldots,c_i-1\) must all move the
\(i\)-th vector. This gives \(e_{c_i}\) in exactly one way, also
when \(r_i=c_i\). Multiplication by \(U\) now gives the required
columns in their original order.
\end{proof}

\begin{example}
For the shape \((2,2,1)/(1)\) take \(R=(1,2,4)\), \(C=(2,4,5)\)
and \(M=7\). With \(\rho=(2,1)\), formula \eqref{eq:select} gives
\[
 [t_2t_4t_5t_7^4\,\ell_{1,1}\ell_{2,2}\ell_{2,3}\ell_{4,4}]
 \,m_{(4,2,1)}(\eig(UDL))
 =2U_{14}U_{45}+2U_{12}U_{25}-3U_{15}.
\]
The first two products both specialize to \(h_3h_1\).
\end{example}

\section{Freezing in the annular chart}\label{sec:annular}

To extract the coefficients in \eqref{eq:coeff}, we shall write the
normalized spectral function as a finite sum in which the powers
of \(t\) and \(\ell\) are fixed within each summand. We do this by
freezing all but the internal upper gaps of the annular chart.

\subsection{Change of coefficients and freezing}\label{sec:freeze}

We work in the classical skew-symmetric case. Write \(A^m\) for a character of a seed torus,
where \(m=(g,h)\in\Z^s\oplus\Z^f\) records the mutable and frozen
exponents. Let \(\vartheta_m\) denote the classical
\(\mathcal A\)-theta series of initial exponent \(m\) in the positive
chamber, with frozen variables inverted. Our exchange columns are
\[
 p=\binom K C,\qquad K^{\mathsf t}=-K.
\]
We need only matrices \(p\) admitting an integral left inverse.
Indeed, in this case \(p\Z^s\) is a direct summand, so we may prescribe
an integral alternating form by
\[
 \Lambda(pa,u)=a^{\mathsf t}u_{\rm mut}
\]
and set it equal to zero on pairs in a chosen complement.
The prescription is consistent since
\(\Lambda(pa,pb)=a^{\mathsf t}Kb\). Thus \(p\) is compatible with
symmetrizer \(\mathrm{Id}_s\). The same form works upon freezing,
with the mutable coordinates restricted accordingly.

For the principal realization \(p_K=\binom K{\mathrm{Id}_s}\) put
\[
 P_{K,g}(z)=\sum_{a\in\Z_{\ge0}^s}
 \bigl[A^{(g,0)+p_Ka}\bigr]\vartheta^{\rm prin}_{(g,0)}\,z^a .
\]
By the change of coefficients formula \cite{MQ,TangQ}, the
coefficient of \(A^{m+pa}\) in \(\vartheta_m\) depends only on
\(K,g,a\). Consequently, if we retain the mutable
indices \(I\subseteq [s]\) and freeze the others, the two theta
series on the same torus are
\begin{equation}\label{freeze:realization}
 \vartheta_m=A^m P_{K,g}\bigl((A^{pe_i})_{i\in[s]}\bigr),\qquad
 \vartheta^I_m=A^m P_{K_{II},m_I}\bigl((A^{pe_i})_{i\in I}\bigr).
\end{equation}
Each normalized series has constant term one and nonnegative integral
coefficients \cite{DM}. The freezing formula of Tang \cite{TangQ}
at \(v=1\) reads
\begin{equation}\label{freeze:expansion}
 \vartheta_m=\sum_{a\in\Z_{\ge0}^s} b_{m,a}\,\vartheta^I_{m+pa},
 \qquad b_{m,a}\in\Z_{\ge0},\qquad b_{m,0}=1 .
\end{equation}
Although this equality holds coefficientwise, it is a finite sum
whenever \(\vartheta_m\) is a Laurent polynomial. In fact the support
on the left contains the support of each contributing summand, hence
also its leading exponent \(m+pa\). These exponents are distinct by
injectivity of \(p\). The same injectivity shows that every normalized
series occurring on the right is then a polynomial.

\subsection{Gap coordinates}\label{sec:grid}

In the product \(UDL\) of Section~\ref{sec:extract} write
\[
 U=\prod_{a=1}^{r}\prod_{i=1}^{M-a}(1+u_{a,i}E_{i,i+1}),
 \qquad r=M-1,
\]
with both indices increasing from left to right. For \(\iota(i)=M-i\)
the upper and lower factors thus occur in the cyclic order
\begin{equation}\label{grid:word}
                         (\iota W,-W)
\end{equation}
of Tang's annular chart \cite{TangS}, where both operations on
\(W\) preserve the order of the letters. Mark the occurrences of
each root \(i\), ignoring signs. Each gap \(v\) between successive
marks of the same root carries a mutable coordinate \(x_v\).

At root \(i\) the internal upper gaps, internal lower gaps, the seam
\(c_i\) from the upper to the lower block and the seam \(o_i\) across
the cut have coordinates
\begin{equation}\label{eq:gaps}
 \frac{u_{\rm next}}{u_{\rm prev}},\qquad
 \frac{\ell_{\rm prev}}{\ell_{\rm next}},\qquad
 c_i=\frac{t_i/t_{i+1}}{u_{\rm last}\ell_{\rm first}},\qquad
 o_i=\ell_{\rm last}u_{\rm first},
\end{equation}
respectively, with subscripts referring to occurrences at \(i\).
Indeed, for \(H_i(z)=\diag(zI_i,I_{M-i})\) we have
\[
 \begin{aligned}
 1+uE_{i,i+1}&=H_i(u)(1+E_{i,i+1})H_i(u^{-1}),\\
 1+\ell E_{i+1,i}&=H_i(\ell^{-1})(1+E_{i+1,i})H_i(\ell).
 \end{aligned}
\]
Multiplying the diagonal factors in each gap gives \eqref{eq:gaps},
since \(D=t_M\prod_{i=1}^r H_i(t_i/t_{i+1})\).

Write \(\Omega\) for the skew form in this chart. At a letter
\(\sigma i\), \(\sigma=\pm1\), denote its preceding and following
\(i\)-gaps by \(L,R\). The contribution to \(\Omega\) is
\begin{equation}\label{grid:tile}
 \sigma\left(-L\wedge R+\tfrac12(L-R)\wedge\sum_J J\right),
\end{equation}
where \(J\) runs over the gaps of the neighboring roots containing
the letter, and \(u\wedge v\) has entries \(1,-1\) at \((u,v),(v,u)\).
We use \(B=\Omega^{\mathsf t}\) for the exchange matrix in column
convention. Thus \((B\gamma)_h=\Omega(\gamma,e_h)\).

\subsection{Freezing the spectral function}\label{sec:spectral}

For \(\alpha\vdash M\) the quotient
\[
             F_\alpha=\frac{m_\alpha(\eig(UDL))}{\det(UDL)}
\]
is unchanged by conjugation and scalar multiplication of \(UDL\).
It therefore gives the normalized spectral function of the annular
holonomy for the word \eqref{grid:word}. Tang's spectral identity \cite{TangS}
says that for some integral label \(\nu\) in this chart
\begin{equation}\label{eq:spectral}
                   F_\alpha=\vartheta^{\mathcal X}_\nu .
\end{equation}
In particular this is a single regular theta function, hence a
Laurent polynomial in the gap variables.

We shall freeze in the principal \(\mathcal A\)-seed. For
\(p=\binom B{\mathrm{Id}}\), the principal realization
\cite{DM,TangS} is
\begin{equation}\label{eq:principal}
 \iota_{\rm prin}(x^v)=A^{pv},\qquad
 \iota_{\rm prin}(\vartheta^{\mathcal X}_\nu)
       =\vartheta^{\rm prin}_{p\nu}.
\end{equation}
In fact \(pv=(\Omega(v,\cdot),v)\) in the gap basis. The change of
coordinates \((v,w)\mapsto(Bv-w,v)\) in \cite{TangS} carries
\((v,0)\) to \(pv\) and identifies the negative chamber there with
the positive principal chamber. The second component retains the
whole label even if \(\Omega\) is degenerate.

We now retain only the internal upper gaps, whose index set we
denote by \(I\). By \eqref{eq:gaps}
the variables \(x_I\) involve only \(U\). In particular neither
seam belongs to \(I\).

\begin{lemma}\label{lem:gapexp}
There are a finite set \(\Gamma_\alpha\) of gap exponents and
positive integers \(b_\gamma\) such that
\begin{equation}\label{eq:gapexp}
 F_\alpha=\sum_{\gamma\in\Gamma_\alpha} b_\gamma x^\gamma
          P_{B_{II},(B\gamma)_I}(x_I).
\end{equation}
All normalized series in this sum are polynomials.
\end{lemma}
\begin{proof}
By \eqref{eq:spectral} and \eqref{eq:principal},
\(\iota_{\rm prin}(F_\alpha)=\vartheta^{\rm prin}_{p\nu}\).
Apply \eqref{freeze:expansion} to this theta function. Projection to the lower block is a left
inverse to \(p\). Every contributing label has the form
\(p\gamma=p(\nu+a)\), with mutable part \((B\gamma)_I\) after
freezing. By \eqref{freeze:realization} the corresponding summand,
apart from its scalar coefficient, is
\[
 A^{p\gamma}P_{B_{II},(B\gamma)_I}
                     \bigl((A^{pe_k})_{k\in I}\bigr).
\]
It lies in the image of \(\iota_{\rm prin}\), which is injective.
Now use the finiteness assertion following \eqref{freeze:expansion}
and pull back the equality.
\end{proof}

Thus the exponents of \(t,\ell\) are constant throughout each
summand. To extract a coefficient in \eqref{eq:coeff} we must
multiply by \(\det(UDL)=\prod_jt_j\) and retain just the summands
with the prescribed exponents. We next identify their upper factors.

\section{Theta expansions on the upper unitriangular group}\label{sec:upper}

By Lemma~\ref{lem:sparse}, to prove Theorem~\ref{thm:expansion}
it suffices to expand each \(f_{\alpha,a,b}\) of \eqref{eq:coeff}.
In Lemma~\ref{lem:gapexp} only the internal upper gaps occur in
the normalized polynomial. The prefactor \(x^\gamma\), however,
can involve both seams. We compute its exponents in the minor
coordinates and then check regularity along each frozen divisor.

\subsection{Prefix minors}
Use the prefix seed of Fujita and Oya \cite{FO} for \(W\), transposed
to \(N_M\). Let \(w\) be the prefix permutation through letter \(q\)
of block \(a\), of color \(M-q\). The coordinate \(X_{a,q}\) has
row set \([1,M-q]\) and column set \(w[1,M-q]\), in increasing
order. Here \(a,q\ge1\), \(a+q\le M\), with equality precisely at
the frozen positions. Set \(X_{0,q}=X_{a,0}=1\).

For \(j=M+1-a-q\) we have
\begin{equation}\label{eq:prefix}
 X_{a,q}
 =\det U_{[j,j+a-1],[M-a+1,M]}
 =\prod_{b=1}^a\ \prod_{s=M+1-b-q}^{M-b}u_{b,s}.
\end{equation}
The first equality follows by deleting the common initial interval
\([1,j-1]\) of the two index sets. The second is the chamber minor
formula of Magee \cite{Magee}, with indices \((a,a+q)\) and
\(\tau_{b,\ell}=u_{b,M+1-\ell}\). Indeed, Magee's word and
\(\iota W\) give the same alternating sequence on restriction to
any two adjacent colors. Thus only commuting factors change order.
Taking ratios of adjacent products
in \eqref{eq:prefix} gives, for \(q=M-a-i\ge0\),
\begin{equation}\label{eq:inverse}
 u_{a,i}=\frac{X_{a,q+1}X_{a-1,q}}{X_{a-1,q+1}X_{a,q}} .
\end{equation}
These inverse monomial substitutions also show that the \(X_{a,q}\)
are algebraically independent. The number of parameters is
\(\dim N_M\), so the factorization map is dominant.

Index the upper gap between occurrences \(a,a+1\) of \(i\) by
\(k=(a,q)\), with \(q=M-a-i\ge1\). In this section \(C\) denotes
the exchange matrix in column convention, the transpose of the row
matrix in \cite{FO}. Then
\begin{equation}\label{eq:column}
 x_k=\frac{u_{a+1,i}}{u_{a,i}}
 =\frac{X_{a+1,q}X_{a,q-1}X_{a-1,q+1}}
        {X_{a,q+1}X_{a-1,q}X_{a+1,q-1}}=X^{Ce_k}.
\end{equation}
As in Tang \cite{TangV}, order the columns by the positions of
their successors. The submatrix on the successor rows is upper
unitriangular, giving the integral left inverse to \(C\) required
in Section~\ref{sec:freeze}.

\subsection{The seam exponents}
Write
\[
         x^\gamma=t^{u(\gamma)}\ell^{v(\gamma)}X^{L_0\gamma}
\]
using \eqref{eq:gaps} and \eqref{eq:inverse}. Here \(u(\gamma),v(\gamma)\)
are exponent vectors. For the open double word the coordinate
formula of Goncharov and Shen \cite{GS} gives the exponent of the
minor at an internal upper gap \(h\) in the coordinate of an
interior gap \(g\) as \(\Omega(e_g,e_h)\). This includes the seam
\(c_i\) between the upper and lower blocks. Closing the word
introduces the seam \(o_i\). We check the exponents for both seams
in our coordinates.

\begin{lemma}\label{lem:seams}
For every character of the gap torus,
\[
              (L_0\gamma)_{\rm mut}=(B\gamma)_I .
\]
In particular \(C_{\rm mut}=B_{II}\).
\end{lemma}
\begin{proof}
Let \(s_{a,i}\) be the sum of the basis vector of \(o_i\) and the
vectors of the internal upper gaps of \(i\) preceding occurrence \(a\).
The upper factor of \(x^{s_{a,i}}\) is \(u_{a,i}\). For the gap \(h\)
from occurrence \(b\) to occurrence \(b+1\) of \(j\), its corresponding
mutable exponent in \eqref{eq:inverse} is
\[
\begin{cases}
 -1 & i=j,\quad a\in\{b,b+1\},\\
  1 & i=j+1,\quad a=b,\\
  1 & i=j-1,\quad a=b+1,\\
  0 & \text{otherwise}.
\end{cases}
\]
This is \(\Omega(s_{a,i},e_h)\). For equal colors the two ends of
\(h\) give the differences of consecutive indicators by
\eqref{grid:tile}. For neighboring colors the two \(j\)-tiles at the
ends of \(h\) together give half the indicator that occurrence \(a\)
of \(i\) lies inside \(h\). The \(i\)-tile in \(h\) gives the other
half, since the difference of the two gap indicators is one precisely
at the selected occurrence. The upper blocks are increasing, giving
the two cases in the display.

Taking first differences proves the assertion on all internal upper
gaps. On the lower internal gaps both sides vanish. For each color,
the product of all its internal upper gaps and both seams is independent
of the upper parameters, by \eqref{eq:gaps}. Its pairing with \(e_h\)
vanishes by cancellation at the ends of the tiles. This accounts also
for \(c_i\). Finally, apply the identity to \(e_k\), \(k\in I\),
and use \eqref{eq:column}.
\end{proof}

\subsection{The coefficient formula}

For \(\gamma\in\Gamma_\alpha\), Lemma~\ref{lem:seams} and
\eqref{freeze:realization} identify the upper factor of the
corresponding term of \eqref{eq:gapexp} as
\begin{equation}\label{eq:localized}
 X^{L_0\gamma}P_{C_{\rm mut},(L_0\gamma)_{\rm mut}}
               \bigl((X^{Ce_k})_{k\in I}\bigr)
 =\vartheta_{L_0\gamma}(X).
\end{equation}
The frozen coordinates of the label \(L_0\gamma\) are the
exponents of the frozen minors in the prefactor \(X^{L_0\gamma}\).

\begin{proposition}\label{prop:fcoeff}
For every \(\alpha\vdash M\) and every pair of exponent vectors
\(a,b\), the coefficient in \eqref{eq:coeff} has the finite expansion
\begin{equation}\label{eq:fcoeff}
 f_{\alpha,a,b}(U)=
 \sum_{\substack{\gamma\in\Gamma_\alpha\\
            u(\gamma)+\mathbf1=a,\ v(\gamma)=b}}
       b_\gamma\,\vartheta_{L_0\gamma}(X),
 \qquad \mathbf1=(1,\ldots,1)\in\Z^M .
\end{equation}
Each \(b_\gamma\) is a positive integer and each theta function
in the sum is regular on \(N_M\).
\end{proposition}

\begin{proof}
Multiply \eqref{eq:gapexp} by \(\det(UDL)=t^{\mathbf1}\).
By \eqref{eq:localized} each summand becomes
\[
 b_\gamma\,t^{u(\gamma)+\mathbf1}\ell^{v(\gamma)}
                  \vartheta_{L_0\gamma}(X).
\]
Comparison of coefficients gives \eqref{eq:fcoeff}. The positivity
of \(b_\gamma\) follows from Lemma~\ref{lem:gapexp}.

It remains to check regularity on the frozen divisors. Put
\(F_i=\det U_{[1,i],[M-i+1,M]}\) for \(1\le i<M\). The open
unipotent cell has coordinate ring
\(\C[N_M][F_1^{-1},\ldots,F_{M-1}^{-1}]\), the upper cluster
algebra of the prefix seed \cite{FO}. By Laurent propagation
\cite{DM,GHKK}, the finite theta functions in \eqref{eq:localized}
belong to this ring. For distinct such functions and nonzero scalars
\(d_g\), Tang's valuation formula \cite{TangV} gives
\[
 \operatorname{ord}_{F_i}\Bigl(\sum_g d_g\vartheta_g\Bigr)
      =\min_g\operatorname{ord}_{F_i}(\vartheta_g).
\]
Here the \(F_i\) are prime, and a function on the open cell extends
to \(N_M\) precisely when all these orders are nonnegative.
Collect equal labels in \eqref{eq:fcoeff}. Their coefficients add
without cancellation. If the sum is nonempty, it is nonzero by
linear independence, and its orders are nonnegative since
\(f_{\alpha,a,b}\) is polynomial in \(U\). The formula therefore
gives the same inequalities for each summand.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:expansion}]
Take \(\alpha=(M-n,\rho)\) and \(S\) as in Lemma~\ref{lem:sparse}.
The immanant is the single coefficient in \eqref{eq:fcoeff} with
\(a=\sum_{i=1}^n e_{c_i}+(M-n)e_M\) and \(b=\mathbf1_S\), the indicator
of \(S\). Proposition~\ref{prop:fcoeff} gives the assertion.
\end{proof}

\section{Schur positivity of the MV basis under Toeplitz restriction}
\label{sec:affine}

Consider the homomorphism
\[
 \mathcal T\colon\C[N_M]\longrightarrow \C[h_1,\ldots,h_{M-1}],
 \qquad U_{ij}\longmapsto h_{j-i}\quad (i<j).
\]
We shall compute it on the upper Mirkovi\'c--Vilonen basis. We use
the normalization of Baumann, Kamnitzer and Knutson \cite{BKK} for
$\SL_M$ with pinning $e_i=E_{i,i+1}$, $f_i=E_{i+1,i}$ and dual group
$\operatorname{PGL}_M$. In the affine Grassmannian
of the dual group, let $S^\mu_+$ and $S^\mu_-$ be the orbits of the
point $t^\mu$ under the upper and lower unipotent loop groups over
$\C((t))$. For $\nu$ a nonnegative sum of simple roots, a stable MV
cycle $Z$ of weight $-\nu$ is the closure of a component of
$S^0_+\cap S^{-\nu}_-$. Its dimension is the height
$\operatorname{ht}(\nu)$, the sum of the simple root coefficients of
$\nu$. We always take fundamental classes of closed cycles.

Choose a dominant weight $\lambda$ large enough that $t^\lambda Z$
lies in the spherical Schubert variety $\overline{\Gr^\lambda}$.
Under geometric Satake its MV vector $[t^\lambda Z]$ belongs to the
simple module of highest weight $\lambda$, with the class of the
point $t^\lambda$ identified with the highest weight vector $v_\lambda$.
Let $v_\lambda^*$ be the functional equal to one on $v_\lambda$ and
zero on all other weight spaces. Then
\[
 b_Z(U)=v_\lambda^*\bigl(U[t^\lambda Z]\bigr),\qquad U\in N_M,
\]
is independent of $\lambda$, and the $b_Z$ form the MV basis.

\begin{proposition}\label{prop:affine}
For every stable MV cycle $Z$ of weight $-\nu$,
\[
 \mathcal T(b_Z)=b_Z\bigl((h_{j-i})_{1\le i,j\le M}\bigr)
 \ \in\!
 \sum_{\beta\vdash\operatorname{ht}(\nu)}\Z_{\ge 0}\,s_\beta .
\]
\end{proposition}

Lam and Rietsch \cite{LR} use the Schubert expansion of MV cycles
to prove positivity of matrix coefficients. To deduce the proposition
from the homology map of Baumann, Kamnitzer and Knutson \cite{BKK}
and affine Schubert calculus \cite{Lam}, it suffices to identify the
images of the first row of \(U\). They determine the specialization
up to the involution \(\omega\) interchanging \(h_j\) and \(e_j\).

\subsection{The homology map}
Put $Y=\Gr_{\SL_M}$, identified with the neutral component of
$\Gr_{\operatorname{PGL}_M}$. Indeed, in the lattice model each
homothety class in this component has a unique representative of
determinant valuation zero. Multiplication by $t$ changes the valuation
by $M$, and units in $\C[[t]]$ preserve every lattice. All the cycles
$Z$ lie in this component since $S^0_+$ does. We use homology with
complex coefficients unless the coefficients are indicated.

\begin{lemma}\label{affine:homology}
With the Pontryagin product on $H_*(Y)$, the linear map
\[
 \mathscr F_0\colon \C[N_M]\longrightarrow H_*(Y),
 \qquad b_Z\longmapsto [Z]
\]
is a unital algebra homomorphism. For $0\le j<M$ set
$c_j=\mathscr F_0(U_{1,j+1})$. Then $c_0=1$ and
$\mathscr F_0(U_{ij})=c_{j-i}$ for $i\le j$.
\end{lemma}

\begin{proof}
Write \(\mathcal G=\Gr_{\operatorname{PGL}_M}\), let \(T^\vee\)
be the diagonal torus of \(\operatorname{PGL}_M\), and put
\(J=\sum_{i=1}^{M-1}E_{i,i+1}\). We use the centralizer description
of equivariant homology of Yun and Zhu \cite{YZ}. In the pinning
above the centralizer and its projection to \(N_M\) are
\[
 \mathcal C=\{(X,RV):[RV,X+J]=0\},\qquad
 \psi(X,RV)=V,
\]
where \(X\) is traceless diagonal, \(R\) is diagonal in \(\SL_M\)
and \(V\in N_M\). Under the identification of the equivariant
parameters with the entries of \(X\), the algebra isomorphism
and the stable cycle formula of Baumann, Kamnitzer and Knutson
\cite{BKK} give
\[
 \Theta\colon\C[\mathcal C]\xrightarrow{\sim}
 H_*^{T^\vee}(\mathcal G),\qquad
 \Theta(\psi^*b_Z)=[Z]_{T^\vee}.
\]
This identity holds before localization. Forgetting equivariance
sets \(X=0\) and preserves the Pontryagin product \cite{YZ}.
Consequently the composite with \(\Theta\psi^*\) sends \(b_Z\)
to \([Z]\). Its image lies in \(H_*(Y)\), since the \(b_Z\) form
a basis and all stable cycles lie in the neutral component.

At \(X=0\), comparing entries in \(RVJ=JRV\) shows that \(RV\)
is constant along each diagonal over any coefficient ring.
In particular \(R\) is scalar,
so \(V\) has the form
\[
              V=1+z_1J+\cdots+z_{M-1}J^{M-1}.
\]
Thus the restrictions of \(\psi^*U_{ij}\) to this fiber depend only
on \(j-i\). This proves both assertions.
\end{proof}

\subsection{The first row}
\begin{lemma}\label{affine:diagonal}
Each $c_j$ is the integral fundamental class of an affine Schubert
variety of complex dimension $j$. The coproduct induced by the diagonal
of $Y$ satisfies
\[
 \Delta c_j=\sum_{a=0}^j c_a\otimes c_{j-a}.
\]
\end{lemma}

\begin{proof}
Take $\lambda=\omega_1$ in the defining representation. Starting with
the first coordinate vector, successive applications of the $f_i$
give the coordinate vectors with coefficient one. These pinned
extremal vectors are MV vectors, and the corresponding stable cycles
are translates by $t^{-\omega_1}$ of finite Schubert varieties in the
minuscule orbit \cite{BKK}. The matrix coefficients of these vectors against
$v_{\omega_1}^*$ are precisely the first row entries $U_{1,j+1}$.

Explicitly, put $\mathcal O=\C[[t]]$ and $D=\diag(t,1,\ldots,1)$,
representing $t^{\omega_1}$. The orbit parametrizes lattices of
colength one in $\mathcal O^M$ containing $t\mathcal O^M$, or
equivalently hyperplanes in $\C^M$. At the fixed point corresponding
to the $(j+1)$-st coordinate vector the defining covector is the
$(j+1)$-st coordinate functional. The negative semi-infinite orbit
selects the lower triangular orbit here. Indeed, under a strictly
dominant diagonal cocharacter as the parameter tends to infinity,
a covector tends projectively to its last nonzero coordinate, in
accordance with \cite{BKK}. The orbit closure $P_j$ thus
consists of covectors up to scale supported on the first $j+1$
coordinates. We obtain
\[
 P_j\simeq\mathbb P^j,\qquad c_j=[D^{-1}P_j].
\]

For a common Iwahori subgroup take $I\subset\SL_M(\mathcal O)$
reducing to lower triangular matrices in the order $2,3,\ldots,M,1$.
Then $DID^{-1}$ lies in $\SL_M(\mathcal O)$ and reduces to lower
triangular matrices in the usual order. Indeed, the entries below the
top in column one were divisible by $t$, and the off-diagonal entries
in row one acquire a factor $t$. Conjugating back shows that
$DID^{-1}$ contains every constant lower triangular matrix of
determinant one. Its orbits on the hyperplanes are exactly the lower
triangular orbits. Consequently $D^{-1}P_j$ is an $I$-orbit closure.
A constant change of basis in $\SL_M$ conjugates $I$ to the standard
Iwahori and acts trivially on homology by connectedness.

Finally the $P_a$ for $a\le j$ form a flag of linear subspaces in
$P_j$. Pairing the diagonal class of $\mathbb P^j$ with products of
powers of the two hyperplane classes gives one when the exponents
sum to $j$. Hence this class is $\sum_{a=0}^j[P_a]\otimes[P_{j-a}]$.
Pushing forward along the translated inclusions into $Y$ proves the
coproduct formula.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:affine}]
Under the graded Hopf isomorphism of affine Schubert calculus
\cite{Lam},
\[
 \Phi\colon H_*(Y,\Z)\xrightarrow{\sim}\Z[h_1,\ldots,h_{M-1}],
 \qquad [X_w]\longmapsto s^{(M-1)}_{\lambda(w)},
\]
a Schubert class goes to the $(M-1)$-Schur function at parameter one
indexed by the corresponding bounded partition. Degrees are halved.
Lam's positivity result \cite{Lam} gives
\[
                 s^{(k)}_\lambda\in
                 \sum_{\beta\vdash|\lambda|}\Z_{\ge0}\,s_\beta
                 \qquad(\lambda_1\le k).
\]
By the theorem of Kumar and Nori recalled in \cite{Lam,LR}, the class of
a closed finite-dimensional subvariety of $Y$ is a nonnegative integral
combination of Schubert classes. In particular $\Phi([Z])$ is
Schur-positive of degree $\operatorname{ht}(\nu)$.

It remains to identify the symmetric functions in the first row.
Write $C_j=\Phi(c_j)$. We have $C_0=1$ and $C_1=s_{(1)}$, since
$c_1$ is the unique degree-two Schubert class with multiplicity one.
By Lemma~\ref{affine:diagonal}, the coefficient of
$s_{(1)}^{\otimes j}$ in the $j$-fold coproduct of $C_j$ is one for
$1\le j<M$. For $s_\beta$ of degree $j$ this coefficient counts
standard tableaux of shape $\beta$, by the Schur coproduct and the
Pieri rule. Each shape has at least one such tableau. If it has both
a second row and a second column, the entry two can be put in either
of two boxes and both choices extend to standard tableaux. Integral
Schur positivity therefore forces $C_j=h_j$ or $C_j=e_j$. For $j\ge3$
the component of bidegree $(j-1,1)$ in $\Delta C_j$ equals
$C_{j-1}\otimes s_{(1)}$. Thus the choice at $j=2$ determines all
subsequent choices.

Extending scalars to $\C$ and applying Lemma~\ref{affine:homology}
to the generators $U_{ij}$ now gives
\[
 \Phi([Z])=(\Phi\circ\mathscr F_0)(b_Z)
          =\omega^\varepsilon\mathcal T(b_Z)
 \qquad\text{for every stable MV cycle }Z,
\]
where the same $\varepsilon\in\{0,1\}$ works for all $Z$.
Since $\omega(s_\beta)=s_{\beta'}$, the Schur positivity of
$\Phi([Z])$ proves the proposition.
\end{proof}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:main}}{Proof of the main theorem}}\label{sec:finish}

\begin{proof}
When \(n=0\) the assertion follows from the empty product.
Otherwise choose an integer \(b\ge\lambda_1\) and put
\[
                 r_i=b-\lambda_i+i,\qquad c_i=b-\mu_i+i .
\]
The two sequences are strictly increasing, \(r_i\ge1\), and
\(r_i\le c_i\). Choose \(M>\max\{c_n,2n,d,3\}\).
Theorem~\ref{thm:expansion} gives a finite sum
\[
          \Imm_{\phi^\rho}(U_{R,C})=\sum_g a_g\vartheta_g,
                   \qquad a_g\in\Z_{\ge0}.
\]
To apply Proposition~\ref{prop:affine}, we identify the summands
in this expansion. For the standard pinning
\(e_i=E_{i,i+1}\) and the prefix-minor seed \eqref{eq:column},
Tang's comparison theorem \cite{TangV} gives the equality of bases
\[
 \bigl\{\vartheta_g:\vartheta_g\in\C[N_M]\bigr\}
      =\bigl\{b_Z:Z\text{ a stable MV cycle}\bigr\}.
\]
Here the exchange columns in \eqref{eq:column} are those of
\(-B_{\rm prefix}\) in Tang's convention. Since each \(\vartheta_g\)
in the expansion is regular on \(N_M\), we may write
\(\vartheta_g=b_{Z_g}\).

The substitution \(\mathcal T\) sends \(U_{r_i,c_j}\) to
\(h_{c_j-r_i}=h_{\lambda_i-i-\mu_j+j}\), including the entries on
and below the diagonal of \(U\). Applying \eqref{eq:duality} and
Proposition~\ref{prop:affine} therefore gives
\[
 [h_\rho]E^\theta_{\lambda/\mu}
  =[s_\theta]\mathcal T\bigl(\Imm_{\phi^\rho}(U_{R,C})\bigr)
  =\sum_g a_g [s_\theta]\mathcal T(b_{Z_g})\ \in\ \Z_{\ge0}.
 \qedhere
\]
\end{proof}

\end{document}